\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\PR}{PR}
\DeclareMathOperator{\CR}{CR}
\DeclareMathOperator{\MRk}{MR}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\cM}{\mathcal{M}}

\title[A Polynomial Defect Below \texorpdfstring{$2r$}{2r} for Non-Commutative Rank]{A Polynomial Defect Below \texorpdfstring{$2r$}{2r} for Non-Commutative Rank,\\
Order-\texorpdfstring{$3$}{3} Tensor Slice Rank, and Multilinear Partition Rank}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
Every linear space of matrices $L$ of commutative rank $r$ has non-commutative rank at most $2r$, and the exterior spaces of Derksen and Makam show that the maximum non-commutative rank $M(r)$ can be as large as $2r - O(r/\log r)$. Earlier upper bounds gave only a super-logarithmic defect below $2r$, and only for $r$ beyond tower-type thresholds. Over an arbitrary field $F$, we prove a polynomial defect below $2r$: for every real exponent $\alpha < \log_2(6/5) \approx 0.2630$, there is an explicit constant $c(\alpha) > 0$ such that $M(r) \le 2r - c(\alpha)\, r^\alpha$ for all $r \ge 1$. In particular, for every $r \ge 1$, every matrix space of commutative rank $r$ and every order-$3$ tensor whose slice pencil has commutative rank $r$ have non-commutative rank and slice rank at most $2r - \frac{3}{4}\, r^{1/4}$ (and at most $2r - \frac{4}{5}\, r^{1/5}$). For multilinear matrix pencils of degree $d \ge 2$ over an infinite field, this sharpens the upper bound on multilinear partition rank to $2^d r - \frac{3}{4}\, d\, r^{1/4}$ when $d \ge 3$ and $4r - \frac{3}{4}\, r^{1/4}$ when $d = 2$. At smaller ranks, the same method yields $M(r) \le 2r - \lfloor \log_2 r \rfloor$ for all $r \ge 16$ and $M(2^m) \le 2^{m + 1} - m - 1$ for all $m \ge 5$, showing that the saving over $2r - s_2(r)$ (where $s_2(r)$ is the binary digit sum of $r$) grows unboundedly with $r$. Together with a finite case table, it also gives $M(r) \le 2r - \lfloor \log_2 r \rfloor - 1$ for every $r \ge 14$ other than $16$, $20$ and $28$, and new upper bounds at small ranks such as $M(25) \le 44$ and $M(31) \le 56$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Comparing the commutative and non-commutative ranks of a linear space of matrices is a central quantitative question surrounding Edmonds' problem on symbolic matrix rank~\cite{FR04,DM18}. Through the correspondence between an order-$3$ tensor and its pencil of matrix slices, sharp upper bounds on non-commutative rank in terms of commutative rank also govern the worst-case slice rank of order-$3$ tensors and, by induction, the partition rank of multilinear matrix pencils~\cite{MZ26,Tom26c}.

Let $F$ be an arbitrary field with algebraic closure $\overline{F}$. For a linear subspace $L \subseteq \Mat_{c_1 \times b_1}(F)$, its \emph{commutative rank} $\crk(L)$ is the maximum rank of a matrix in $L_{\overline{F}} := L \otimes_F \overline{F}$ (equivalently, the generic rank over $F(x_1, \dots, x_m)$), and its \emph{non-commutative rank} $\ncrk_F(L)$ equals the minimum sum $p + q$ of a $(p, q)$-compression of $L_{\overline{F}}$, i.e., a $(c_1 - p) \times (b_1 - q)$ zero block in adapted bases of $\overline{F}^{c_1}$ and $\overline{F}^{b_1}$~\cite[Theorem~1]{FR04}. Since minimal compression size is invariant under arbitrary field extensions~\cite[Lemma~2.1]{Tom26c}, we write $\ncrk(L) := \ncrk_{\overline{F}}(L_{\overline{F}}) = \ncrk_F(L)$. For each integer $r \ge 0$, set
\[
  M(r) := \max_{\substack{L \subseteq \Mat_{c_1 \times b_1}(F) \\ \crk(L) = r}} \ncrk(L), \qquad
  \Delta(r) := 2 r - M(r) \quad (r \ge 1).
\]
All bounds on $M(r)$ in this paper hold over an arbitrary field $F$, of any characteristic and cardinality. Every induction below runs with $M := M_{\overline{F}}$, the maximum over subspaces of $\Mat_{c_1 \times b_1}(\overline{F})$; since $\ncrk_F(L) = \ncrk_{\overline{F}}(L_{\overline{F}})$, we have $M_F(r) \le M_{\overline{F}}(r)$, so the resulting bounds hold over $F$ as well.

By classical results of Flanders, Fortin--Reutenauer, and Derksen--Makam~\cite{Fla62,FR04,DM18}, we have $r \le M(r) \le 2r - 1$ for all $r \ge 1$, while the exterior-multiplication spaces $X(p, 2p + 1)$ have commutative rank $r = \binom{2p}{p}$ and non-commutative rank $\binom{2p + 1}{p} = 2r - \frac{1}{p + 1}\binom{2p}{p}$, giving the Catalan upper bound $\Delta(r) = O(r / \log r)$ along an infinite sequence of ranks~\cite{DM18}. On the side of lower bounds on $\Delta(r)$, our earlier work~\cite[Theorem~1.2]{Tom26c} established the logarithmic bound $\Delta(r) \ge \lfloor (\log_2 r) / 3 \rfloor + 2$ for all $r \ge 7$ together with a bootstrapped super-logarithmic lower bound $\Delta(r) \ge c_K \prod_{j = 1}^K \log_2^{(j)} r$ for all $r \ge R_K$ above a tower threshold $R_K$. Subsequent work determined exact values of $M(r)$ through $r = 13$ and improved the doubling-recursion upper bound to $H_{17}^*(r) := 2r - s_2(r) - I(r; 4, 6) - I(r; 8, 12) - 2 I(r; 12, 14) - I(r; 14, 15) - I(r; 16, 18)$, which improves on $2r - s_2(r)$ by at most $3$~\cite{Tom26d,Tom26f}. That work posed two concrete questions~\cite[Open Question~(4)]{Tom26f}: whether $\Delta(r)$ grows polynomially as $r^{\Omega(1)}$ between the iterated-logarithm lower bound and the $O(r / \log r)$ upper bound, and whether the saving $2r - s_2(r) - M(r)$ grows unboundedly with $r$.

In this paper we answer both questions affirmatively. The main technical tool is a compression bound for an arbitrary Schur-complement rank $\sigma \ge 0$ (Proposition~\ref{prop:master-schur}), proved by combining a formal Laurent-series rank inequality (Lemma~\ref{lem:laurent-rank}) with a rank-nullity count on a bordered residual block. Whereas the reduction in~\cite[Lemma~3.1]{Tom26f} handled only $\sigma \in \{0, 1\}$ and required pure column compression $(0, q)$ to be the unique minimal compression of an off-diagonal block $Q$ in a decomposition around a rank-$r$ matrix, we take a minimal compression $(p^*, q^*)$ of $Q$ with $p^*$ as large as possible, write $Q_{12}$ and $Q_{21}$ for its top-right and bottom-left blocks, and apply Proposition~\ref{prop:master-schur} to $Q_{21}$. We choose $p^*$ as large as possible; this has two consequences. First, $(0, q^*)$ is then the unique minimal compression of $Q_{21}$ for every value of the slack parameter $\Delta_Q$ introduced in Section~\ref{sec:poly}. Second, every compression of $Q_{21}$ lifts, through an admissible basis change, to a compression of $Q$, and in the process $\Delta_Q$ decreases by $\delta_1 := 2\crk(Q_{12}) - p^*$. Tracking $\delta_1$ through the induction and using subadditivity of the defect on the two auxiliary blocks of Proposition~\ref{prop:master-schur}, we arrive at the quadratic $6 x^2 + x - 5 = 0$ in $x = 2^{-\alpha}$, whose positive root $x = \frac{5}{6}$ gives the critical exponent $\alpha^* := \log_2(6/5) \approx 0.2630 > \frac{1}{4}$.

\subsection{Main results}

For an order-$3$ tensor $T \in F^{n_1 \times n_2 \times n_3}$, its \emph{slice rank} $\SR_F(T)$ over $F$ is the least number of slice tensors (outer products of a vector in one mode with a matrix in the other two) summing to $T$, and for an $\cM_d$-matrix $M(x_1, \dots, x_d)$ of multilinear degree $d \ge 1$ over $F$, $\CR(M)$, $\MRk_F(M)$, and $\PR_F(M)$ denote its commutative rank, maximum evaluation rank over $F$, and multilinear partition rank as in~\cite{MZ26,Tom26c}.

\begin{theorem}\label{thm:poly-defect}
Set $\alpha^* := \log_2(6/5) \approx 0.263034 > \frac{1}{4}$, and let $F$ be an arbitrary field.
\begin{enumerate}[label=(\arabic*)]
  \item For every real number $0 < \alpha < \alpha^*$, there exists an explicit constant $c(\alpha) > 0$ such that for every integer $r \ge 1$, every linear matrix space $L \subseteq \Mat_{c_1 \times b_1}(F)$ with $\crk(L) = r$ satisfies
  \[
    \ncrk_F(L) \le 2r - c(\alpha)\, r^\alpha,
  \]
  and every order-$3$ tensor $T \in F^{n_1 \times n_2 \times n_3}$ whose slice-matrix pencil $M(x) := \sum_{i = 1}^{n_1} x_i T_{i, \cdot, \cdot}$ has commutative rank $r := \max_{x \in \overline{F}^{n_1}} \rank M(x) \ge 1$ satisfies
  \[
    \SR_F(T) \le 2r - c(\alpha)\, r^\alpha.
  \]
  \item Explicitly, for every integer $r \ge 1$,
  \[
    M(r),\; \SR_F(T) \le 2r - \frac{3}{4}\, r^{1/4}
    \qquad \text{and} \qquad
    M(r),\; \SR_F(T) \le 2r - \frac{4}{5}\, r^{1/5}.
  \]
  Moreover, using Theorem~\ref{thm:log-and-pow2}(1) for the base cases, $M(r)$ and $\SR_F(T)$ are at most $2r - \frac{4}{5}\, r^{13/50}$ for every $r \ge 1$.
  \item For every integer $r \ge 2$ and every $0 < \alpha < \alpha^*$, the quantity
  \[
    \delta_M(r) := 2r - \max_{\substack{x, y \ge 0 \\ x + y \le r}} \Bigl(\min\bigl(r, M(x)\bigr) + \min\bigl(r, M(y)\bigr)\Bigr)
  \]
  of~\cite[Theorem~1.3(2)]{Tom26c} satisfies $\delta_M(r) \ge c(\alpha)\, r^\alpha$, and in particular $\delta_M(r) \ge \frac{3}{4}\, r^{1/4}$. Consequently, for every degree $d \ge 2$ and every $\cM_d$-matrix $M(x_1, \dots, x_d)$ over $F$ with commutative rank $r := \CR(M) \ge 2$ (assuming either that $F$ is infinite or that $F$ is finite with $\MRk_F(M) = r$),
  \[
    \PR_F(M) \le 4r - \frac{3}{4}\, r^{1/4} \quad (d = 2), \qquad
    \PR_F(M) \le 2^d r - \frac{3}{4}\, d\, r^{1/4} \quad (d \ge 3).
  \]
\end{enumerate}
\end{theorem}

The explicit bounds $2r - \frac{3}{4}\, r^{1/4}$ and $2r - \frac{4}{5}\, r^{1/5}$ in Theorem~\ref{thm:poly-defect}(2) require no small-rank values of $\Delta$ beyond the bound $\Delta(t) \ge 3$ for $t \ge 7$ from~\cite[Theorem~1.2(1)]{Tom26c}; the inductions start at $R_0 = 256$ and $R_0 = 32$, respectively. At small and moderate ranks, applying Proposition~\ref{prop:master-schur} with the target bound $2r - \lfloor \log_2 r \rfloor$ triples the slope $\frac{1}{3} \log_2 r$ of~\cite[Theorem~1.2(2)]{Tom26c} starting at $r = 16$, and produces an unbounded saving over $2r - s_2(r)$ along powers of two.

\begin{theorem}\label{thm:log-and-pow2}
Let $F$ be an arbitrary field.
\begin{enumerate}[label=(\arabic*)]
  \item For every integer $r \ge 16$,
  \[
    M(r) \le 2r - \lfloor \log_2 r \rfloor \qquad \text{and} \qquad \SR_F(T) \le 2r - \lfloor \log_2 r \rfloor
  \]
  for every order-$3$ tensor $T$ whose slice-matrix pencil has commutative rank $r$.
  \item In addition, $M(18) \le 31$, $M(24) \le 43$, $M(26) \le 46$, $M(30) \le 55$, and $M(32) \le 58$. For every integer $m \ge 5$,
  \[
    M(2^m) \le 2^{m + 1} - m - 1,
  \]
  so along powers of two $r = 2^m \ge 32$ the saving $2r - s_2(r) - M(r)$ is at least $m = \log_2 r$.
\end{enumerate}
\end{theorem}

Applying the compression argument rank by rank, with all bounds available so far, we gain one more unit at every rank from $29$ on.

\begin{theorem}\label{thm:log-plus-one}
Let $F$ be an arbitrary field. For every integer $r \ge 14$ with $r \notin \{16, 20, 28\}$,
\[
  M(r) \le 2r - \lfloor \log_2 r \rfloor - 1;
\]
in particular $\Delta(r) \ge \lfloor \log_2 r \rfloor + 1$ for all $r \ge 29$, and the same bound holds for $\SR_F(T)$ whenever the slice-matrix pencil of $T$ has commutative rank $r$.
\end{theorem}

At powers of two this is the bound of Theorem~\ref{thm:log-and-pow2}(2); Theorem~\ref{thm:log-plus-one} extends it to all $r \ge 29$. Its base range uses the following bounds at small ranks.

\begin{proposition}\label{prop:small-drops}
Over an arbitrary field, $M(25) \le 44$, $M(31) \le 56$, $M(33) \le 60$, $M(34) \le 62$, $M(35) \le 63$, $M(36) \le 66$, $M(38) \le 70$, $M(39) \le 71$, and $M(40) \le 73$. Consequently $M(50) \le 94$, $M(51) \le 95$, $M(62) \le 118$, and $M(2^m - 1) \le 2^{m + 1} - m - 3$ for every $m \ge 5$.
\end{proposition}

\emph{Proof overview.}
Section~\ref{sec:schur} establishes the Schur-complement compression bound. Lemma~\ref{lem:laurent-rank} controls how much the subleading coefficient of a formal power series in $t^{-1}$ can map the kernel of the leading term outside its image, in terms of the gap between the series rank and the leading rank. In Proposition~\ref{prop:master-schur}, we apply this inequality to a matrix space $Q_0$ of commutative rank $k$ whose only minimal compression is $(0, q_0)$. We expand $Q_0$ around a rank-$k$ matrix and compress its lower-left block, obtaining a Schur complement whose rank $\sigma$ is bounded above by the commutative rank of the upper-right block $Q_Q$. We take a minimal compression of the rows of $Q_Q$ covered by those columns; Lemma~\ref{lem:laurent-rank} then bounds the commutative rank of a bordered residual matrix and turns it into an upper bound on $q_0$ for every $\sigma \ge 0$.

Sections~\ref{sec:poly} and~\ref{sec:log} apply Proposition~\ref{prop:master-schur} by strong induction on $r$. For Theorem~\ref{thm:poly-defect}, we take $g(t) = c\, t^\alpha$ and pass from the smaller off-diagonal block $Q$ of a minimal counterexample to $Q_{21}$ at maximal $p^*$. Because the two auxiliary blocks produced by Proposition~\ref{prop:master-schur} have commutative ranks summing to at least roughly $r / 4$, subadditivity of $t \mapsto t^\alpha$ bounds their combined defect from below. Because we retain the term $-6\delta_1$, the function $h(\theta)$ of Section~\ref{sec:poly} is strictly increasing in the normalized rank $\theta = \crk(Q_{12}) / r$, so it suffices to verify the final inequality at $\theta = 0$, where it holds for all $0 < \alpha < \log_2(6/5)$; the multilinear partition-rank bound in part~(3) follows from subadditivity of $t^\alpha$ in $\delta_M(r)$ and~\cite[Theorem~1.3(2)]{Tom26c}. In Section~\ref{sec:log}, the induction of Section~\ref{sec:poly} with $g(r) = \lfloor \log_2 r \rfloor$, starting from the bounds $H_{17}^*(r)$ of~\cite[Theorem~1.2(3)]{Tom26f}, proves Theorem~\ref{thm:log-and-pow2}. Section~\ref{sec:logplus} recasts this argument as an exclusion criterion (Lemma~\ref{lem:exclusion}) and proves Proposition~\ref{prop:small-drops} and Theorem~\ref{thm:log-plus-one}. The proofs are algebraic, except that the base range $29 \le r \le 255$ of Theorem~\ref{thm:log-plus-one} and the small ranks of Proposition~\ref{prop:small-drops} rest on finite case tables, printed in full (Tables~\ref{tab:prop-cases} and~\ref{tab:thm-cases}), each row an arithmetic check that can be verified by hand. An ancillary Python script in the archival package regenerates and checks both tables, and independently checks finite-field test instances of Lemma~\ref{lem:laurent-rank} and Proposition~\ref{prop:master-schur}, the threshold inequalities of Theorem~\ref{thm:poly-defect}, Table~\ref{tab:defects}, and the small-rank cases of Theorem~\ref{thm:log-and-pow2}.

\section{A Formal Laurent-Series Bound and Schur-Complement Compression}\label{sec:schur}

We begin with an elementary rank inequality for formal power series in $t^{-1}$ over an arbitrary field.

\begin{lemma}\label{lem:laurent-rank}
Let $K$ be any field, and let $S(t) = S_0 + t^{-1} S_1 + O(t^{-2}) \in \Mat_{m_1 \times m_2}(K[[t^{-1}]])$ be a matrix of formal power series in $t^{-1}$ with $S_0, S_1 \in \Mat_{m_1 \times m_2}(K)$. Set $c_0 := \rank_K(S_0)$ and $\sigma := \rank_{K((t^{-1}))}(S(t))$. Then $\sigma \ge c_0$, and the $K$-linear map $\overline{S}_1 : \ker_K(S_0) \to K^{m_1} / \im_K(S_0)$ induced by $S_1$ satisfies
\[
  \rank_K(\overline{S}_1) \le \sigma - c_0.
\]
\end{lemma}

\begin{proof}
Choose $U \in \GL_{m_1}(K)$ and $V \in \GL_{m_2}(K)$ such that $U S_0 V = \bigl(\begin{smallmatrix} I_{c_0} & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$. Then
\[
  U S(t) V = \begin{pmatrix} I_{c_0} + t^{-1} A_1 + O(t^{-2}) & t^{-1} B_1 + O(t^{-2}) \\ t^{-1} C_1 + O(t^{-2}) & t^{-1} D_1 + O(t^{-2}) \end{pmatrix},
\]
where the bottom-right $(m_1 - c_0) \times (m_2 - c_0)$ block $D_1$ over $K$ represents the induced map $\overline{S}_1 : \ker_K(S_0) \to K^{m_1} / \im_K(S_0)$. Set $m := \rank_K(D_1)$. If $m = 0$, the top-left $c_0 \times c_0$ block $I_{c_0} + O(t^{-1})$ has determinant $1 + O(t^{-1}) \neq 0$ in $K[[t^{-1}]]$, proving $\sigma \ge c_0 = c_0 + m$.

For $m \ge 1$, select an $m \times m$ submatrix $D_{1, \mathrm{sub}}$ of $D_1$ with $\det(D_{1, \mathrm{sub}}) = d \in K \setminus \{0\}$. Bordering $D_{1, \mathrm{sub}}$ by the first $c_0$ rows and columns gives a $(c_0 + m) \times (c_0 + m)$ submatrix of $U S(t) V$ whose top-left $c_0 \times c_0$ block is $I_{c_0} + O(t^{-1})$ and whose remaining entries all belong to $t^{-1} K[[t^{-1}]]$. In the Leibniz expansion $\sum_{\pi \in S_{c_0 + m}} \sgn(\pi) \prod_i M_{i, \pi(i)}$ of its determinant, every permutation $\pi$ takes $m$ entries from the last $m$ rows, contributing $t^{-1}$-valuation at least $m$. Any permutation that does not fix $\{1, \dots, c_0\}$ pointwise also picks at least one off-diagonal entry from the first $c_0$ rows, raising the $t^{-1}$-valuation to at least $m + 1$. The permutations fixing $\{1, \dots, c_0\}$ pointwise sum to $t^{-m} \det(D_{1, \mathrm{sub}}) + O(t^{-m - 1}) = d t^{-m} + O(t^{-m - 1}) \neq 0$. Thus this $(c_0 + m) \times (c_0 + m)$ minor is nonzero in $K((t^{-1}))$, giving $c_0 + m \le \sigma$, i.e., $\rank_K(\overline{S}_1) = m \le \sigma - c_0$.
\end{proof}

We now prove the Schur-complement compression bound for arbitrary Schur-complement rank $\sigma \ge 0$, generalizing~\cite[Lemma~3.1(2)]{Tom26f} (which treated $\sigma \in \{0, 1\}$).

\begin{proposition}\label{prop:master-schur}
Let $Q_0 \subseteq \Mat_{r_0 \times q_0}(\overline{F})$ be a linear matrix space of arbitrary dimension with $k := \crk(Q_0) \ge 1$ and $q_0 := \ncrk(Q_0) > k$, and suppose that $(0, q_0)$ is the unique minimal compression of $Q_0$ (meaning $Q_0$ admits no $(u, v)$-compression of size $u + v \le q_0$ with $u \ge 1$). Then $r_0 > q_0 > k$. Pick $B_0 \in Q_0$ of rank $k$; in adapted bases of $\overline{F}^{r_0}$ and $\overline{F}^{q_0}$ putting $B_0 = \diag(I_k, 0)$, write
\[
  Q_0(t, x) = \begin{pmatrix} t I_k + P_Q(x) & Q_Q(x) \\ R_Q(x) & 0 \end{pmatrix},
\]
where $Q_Q$ has size $k \times n_{QQ}$ with $n_{QQ} := q_0 - k > 0$, $\ncrk(Q_Q) = n_{QQ}$, and $r_{Q_Q} := \crk(Q_Q) \ge 1$, while $R_Q$ has size $(r_0 - k) \times k$ with $R_Q Q_Q \equiv 0$ and $r_{R_Q} := \crk(R_Q) \le k - r_{Q_Q}$. Let $(a, b)$ be any minimal compression of $R_Q$ ($a + b = \ncrk(R_Q)$), inducing the $(k + a, b)$-compression of $Q_0$ with coordinate splits $\{1, \dots, k\} = C_{\mathrm{unc}} \sqcup C_{\mathrm{cov}}$ of sizes $k - b$ and $b$, and $\{k + 1, \dots, r_0\} = R_{\mathrm{cov}} \sqcup R_{\mathrm{unc}}$ of sizes $a$ and $r_0 - k - a$, top-right block
\[
  Q_{0, 12}(t, x) = \begin{pmatrix} t I_{k - b} + P_{uu}(x) & Q_u(x) \\ P_{cu}(x) & Q_c(x) \\ R_{1, u}(x) & 0 \end{pmatrix},
\]
and Schur complement
\[
  S(t, x) := \binom{Q_c(x)}{0} - \binom{P_{cu}(x)}{R_{1, u}(x)} (t I_{k - b} + P_{uu}(x))^{-1} Q_u(x)
\]
of rank $\sigma := \rank_{\overline{F}(t, x)} S(t, x)$. Let $(p_c, q_c)$ be any minimal compression of $Q_c$, written in adapted bases as $Q_c = \bigl(\begin{smallmatrix} Q_{c, 11} & Q_{c, 12} \\ Q_{c, 21} & 0 \end{smallmatrix}\bigr)$ with $c_{12}' := \crk(Q_{c, 12})$ and $c_{21}' := \crk(Q_{c, 21})$. Set $c_0 := \crk(Q_c)$; then $c_{12}' + c_{21}' \le c_0 \le \min(\sigma, b)$, $p_c = \ncrk(Q_{c, 12}) \le M(c_{12}')$, and $q_c = \ncrk(Q_{c, 21}) \le M(c_{21}')$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $a + b > n_{QQ}$, $\crk(Q_{0, 12}) = (k - b) + \sigma$, and $\sigma \le r_{Q_Q}$.
  \item Whenever $k - b + p_c > 0$, $Q_0$ admits a compression with at least $k - b + p_c$ rows and total size at most $k + p_c + M(\mathrm{arg})$, where
  \[
    \mathrm{arg} := (k - b) - (r_{Q_Q} - \sigma) + c_{21}' \in [0, k],
  \]
  and consequently
  \[
    q_0 < k + p_c + M\bigl((k - b) - (r_{Q_Q} - \sigma) + c_{21}'\bigr).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Because $(0, q_0)$ is the unique minimal compression of $Q_0$, we must have $r_0 > q_0$ (otherwise $(r_0, 0)$ would be a compression of size at most $q_0$ with $r_0 \ge k \ge 1$ rows). Expanding around $B_0 = \diag(I_k, 0)$ produces a zero bottom-right block and satisfies $R_Q Q_Q \equiv 0$ by~\cite[Lemma~3.1(1)]{Tom26c}, whence $r_{R_Q} \le k - r_{Q_Q}$. Covering the first $k$ columns of $Q_0$ together with a minimal compression of $Q_Q$ gives $q_0 = \ncrk(Q_0) \le k + \ncrk(Q_Q) \le k + n_{QQ} = q_0$, so $\ncrk(Q_Q) = n_{QQ} > 0$ and hence $r_{Q_Q} \ge 1$.

(1) The induced $(k + a, b)$-compression of $Q_0$ has $k + a \ge k > 0$ rows, so uniqueness of $(0, q_0)$ forces $k + a + b > q_0 = k + n_{QQ}$, i.e., $a + b > n_{QQ}$. Since $\det(t I_{k - b} + P_{uu}(x))$ is monic of degree $k - b$ in $t$, block Gaussian elimination over $\overline{F}(t, x)$ gives $\crk(Q_{0, 12}) = (k - b) + \sigma$. Furthermore,
\[
  S(t, x) = \left[\begin{pmatrix} 0 & I_b \\ 0 & 0 \end{pmatrix} - \binom{P_{cu}(x)}{R_{1, u}(x)}(t I_{k - b} + P_{uu}(x))^{-1}\begin{pmatrix} I_{k - b} & 0 \end{pmatrix}\right] \begin{pmatrix} Q_u(x) \\ Q_c(x) \end{pmatrix}
\]
factors on the right through $Q_Q(x) = \binom{Q_u(x)}{Q_c(x)}$, so $\sigma = \rank_{\overline{F}(t, x)} S(t, x) \le \rank_{\overline{F}(x)} Q_Q(x) = r_{Q_Q}$.

(2) Apply conjugation $G \in \GL_b(\overline{F})$ on the $b$ coordinates of $C_{\mathrm{cov}}$ (acting by $G$ on rows $C_{\mathrm{cov}}$ and $G^{-1}$ on columns $C_{\mathrm{cov}}$) and column operations $H \in \GL_{n_{QQ}}(\overline{F})$ on the last $n_{QQ}$ columns of $Q_0$ to expose the minimal $(p_c, q_c)$-compression $Q_c = \bigl(\begin{smallmatrix} Q_{c, 11} & Q_{c, 12} \\ Q_{c, 21} & 0 \end{smallmatrix}\bigr)$, splitting $C_{\mathrm{cov}} = C_1 \sqcup C_2$ (of sizes $p_c$ and $b - p_c$) and $\{k + 1, \dots, q_0\} = J_1' \sqcup J_2'$ (of sizes $q_c$ and $n_{QQ} - q_c$). Conjugating $C_{\mathrm{cov}}$ preserves $t I_b$, leaves $C_{\mathrm{unc}}$, $Q_u$, $R_{1, u}$, and the $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$ zero block untouched, and left-multiplies $S(t, x)$ by $\diag(G, I_a)$, while $H$ right-multiplies $S(t, x)$; thus $\sigma$, $r_{Q_Q}$, and $c_0$ are unchanged. (When $b = 0$, $Q_c$ is empty and $c_0 = p_c = q_c = c_{12}' = c_{21}' = 0$.)

Over $K := \overline{F}(x)$, expand $S(t, x) = S_0(x) + t^{-1} S_1(x) + O(t^{-2}) \in \Mat_{(b + a) \times n_{QQ}}(K[[t^{-1}]])$, where $S_0 = \binom{Q_c}{0}$ has rank $c_0$ and $S_1 = -\binom{P_{cu}}{R_{1, u}} Q_u$. Set $K_0 := \ker_K(Q_c) = \ker_K(S_0) \subseteq K^{n_{QQ}}$, which has codimension $c_0$. Because $Q_c|_{K_0} = 0$, we have $\ker_K(Q_Q) \subseteq K_0$ and hence
\[
  \dim_K Q_u(K_0) = \dim_K Q_Q(K_0) = (n_{QQ} - c_0) - (n_{QQ} - r_{Q_Q}) = r_{Q_Q} - c_0.
\]
Split $P_{cu} = \binom{P_{C_1, u}}{P_{C_2, u}}$ along $C_1 \sqcup C_2$ and set $B' := \binom{P_{C_2, u}}{R_{1, u}}$ of size $(b - p_c + a) \times (k - b)$. Let $\rho : K^{b + a} \twoheadrightarrow K^{b - p_c + a}$ be the coordinate projection onto rows $C_2 \sqcup R_{\mathrm{cov}}$. Since $Q_{c, 22} = 0$, we have $\rho(\im_K S_0) = W_0 := \im_K\binom{Q_{c, 21}}{0}$ and $\rho(S_1(K_0)) = -B'(Q_u(K_0))$. By Lemma~\ref{lem:laurent-rank}, $\dim_K(S_1(K_0) \bmod \im_K S_0) \le \sigma - c_0$, so the quotient map $\pi_{W_0} : K^{b - p_c + a} \to K^{b - p_c + a} / W_0$ satisfies
\[
  \dim_K \pi_{W_0}\bigl(B'(Q_u(K_0))\bigr) \le \sigma - c_0.
\]
Putting $V_{\mathrm{hit}} := \ker\bigl(\pi_{W_0} \circ B'|_{Q_u(K_0)}\bigr) \subseteq Q_u(K_0)$, rank-nullity gives
\[
  \dim_K V_{\mathrm{hit}} \ge \dim_K Q_u(K_0) - (\sigma - c_0) = (r_{Q_Q} - c_0) - (\sigma - c_0) = r_{Q_Q} - \sigma \ge 0.
\]

Now form the $(b - p_c + a) \times (k - b + q_c)$ submatrix
\[
  \widehat{B}' := \begin{pmatrix} P_{C_2, u} & Q_{c, 21} \\ R_{1, u} & 0 \end{pmatrix}.
\]
Because $\widehat{B}'$ sits on $(C_2 \sqcup R_{\mathrm{cov}}) \times (C_{\mathrm{unc}} \sqcup J_1')$, it is disjoint from the diagonal $t I_k$ block and therefore independent of $t$, so $\crk(\widehat{B}') = \rank_K(\widehat{B}')$. Let $\pi_1 : \ker_K(\widehat{B}') \to K^{k - b}$ denote projection onto the first $k - b$ coordinates. Every $v \in V_{\mathrm{hit}}$ satisfies $B' v \in W_0 = \im_K\binom{Q_{c, 21}}{0}$, so there exists $z \in K^{q_c}$ with $\widehat{B}' \binom{v}{z} = 0$, giving $V_{\mathrm{hit}} \subseteq \im(\pi_1)$. Meanwhile $\ker(\pi_1) = \{0\} \times \ker_K(Q_{c, 21})$ has dimension $q_c - c_{21}'$. Rank-nullity on $\pi_1$ yields $\dim_K \ker_K(\widehat{B}') \ge (r_{Q_Q} - \sigma) + (q_c - c_{21}')$, whence
\[
  \crk(\widehat{B}') = (k - b + q_c) - \dim_K \ker_K(\widehat{B}') \le (k - b) - (r_{Q_Q} - \sigma) + c_{21}' =: \mathrm{arg}.
\]
Note that $\mathrm{arg} \ge \crk(\widehat{B}') \ge 0$, and since $r_{Q_Q} - \sigma \ge 0$ and $c_{21}' \le c_0 \le b$, we also have $\mathrm{arg} \le (k - b) + b = k$.

Finally, cover $Q_0$ by the $k - b + p_c$ rows of $C_{\mathrm{unc}} \sqcup C_1$, the $b$ columns of $C_{\mathrm{cov}}$, and a minimal $(u'', v'')$-compression of $\widehat{B}'$ ($u'' + v'' = \ncrk(\widehat{B}') \le M(\mathrm{arg})$). Every remaining entry of $Q_0$ vanishes: rows $R_{\mathrm{unc}}$ vanish on $C_{\mathrm{unc}} \sqcup J_1' \sqcup J_2'$; rows $C_2 \sqcup R_{\mathrm{cov}}$ vanish on $J_2'$ since $Q_{c, 22} = 0$; and the block $(C_2 \sqcup R_{\mathrm{cov}}) \times (C_{\mathrm{unc}} \sqcup J_1')$ is $\widehat{B}'$, covered by $(u'', v'')$. This produces a compression of $Q_0$ with $u' = (k - b + p_c) + u'' \ge k - b + p_c > 0$ rows and total size $(k - b + p_c) + b + u'' + v'' \le k + p_c + M(\mathrm{arg})$. By uniqueness of $(0, q_0)$, we obtain $q_0 < k + p_c + M(\mathrm{arg})$.
\end{proof}

\section{Polynomial Defects Below \texorpdfstring{$2r$}{2r} and \texorpdfstring{$2^d r$}{2\^{}d r}}\label{sec:poly}

Whenever a linear matrix space $L \subseteq \Mat_{c_1 \times b_1}(\overline{F})$ of commutative rank $r$ is decomposed around a rank-$r$ element $A = \diag(I_r, 0)$ into $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$, an \emph{admissible} basis change means a conjugation on $\{1, \dots, r\}$ together with independent row operations on $\{r + 1, \dots, c_1\}$ and column operations on $\{r + 1, \dots, b_1\}$. By~\cite[Lemma~3.1(1)]{Tom26f} (which follows from~\cite[Lemma~2.1]{Tom26e} and $R_1 Q_{12} \equiv 0$), setting $r_{\min} := \min\{m \ge 0 : M(m) \ge N\}$ (where $N := \ncrk(L) - r \ge 1$) and $\Delta_Q := (r - r_R) - r_{\min} \ge 0$, every $(p, q)$-compression of $Q(L)$ satisfies
\begin{equation}\label{eq:comp-ineq}
  p \ge 2\crk(Q_{12}) - \Delta_Q.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:poly-defect}]
(1)--(2) Fix any real number $0 < \alpha < \alpha^* = \log_2(6/5)$. Putting $x := 2^{-\alpha} \in (\frac{5}{6}, 1)$, we have
\[
  4 + (1 - 2^{-\alpha}) - 6 \cdot 4^{-\alpha} = 5 - x - 6 x^2 = -(6 x - 5)(x + 1) < 0,
\]
$2 \cdot 4^{-\alpha} > 2 \cdot \frac{25}{36} > 1$, and $\eta_\infty(\alpha) := (1 - 2^{-\alpha})^{1/\alpha} < (1/6)^{1/0.264} < 0.0012 < \frac{1}{6}$.

For any $c \in (0, 1]$ and any real $r \ge 1$, define
\[
  u(r) := c\, r^{\alpha - 1}, \qquad
  \gamma(r) := 1 - 2^{-\alpha}\bigl(1 - u(r)\bigr)^\alpha, \qquad
  \eta_1(r) := \gamma(r)^{1/\alpha}, \qquad
  \beta_0(r) := \frac{1}{4} - \frac{3}{4}\, u(r).
\]
Notice that for fixed $c \in (0, 1]$ and $r > 1$, we have $u(r) < 1$ so $\gamma(r) > 0$ is well-defined; moreover $u(r)$, $\gamma(r)$, and $\eta_1(r)$ are strictly decreasing in $r > 1$, while $\beta_0(r)$ and $\beta_0(r) - u(r)$ are strictly increasing in $r > 1$. As $r \to \infty$, we have $u(r) \to 0$, $\gamma(r) \to 1 - 2^{-\alpha}$, $\eta_1(r) \to \eta_\infty(\alpha)$, and $\beta_0(r) \to \frac{1}{4}$, so
\begin{align*}
  \beta_0(r) - u(r) - \frac{3}{2}\,\eta_1(r) &\longrightarrow \frac{1}{4} - \frac{3}{2}\,\eta_\infty(\alpha) > 0, \\
  2\Bigl(\beta_0(r) - \frac{1}{2}\,\eta_1(r)\Bigr)^{\!\alpha} &\longrightarrow 2\Bigl(\frac{1}{4} - \frac{1}{2}\,\eta_\infty(\alpha)\Bigr)^{\!\alpha} > 1, \\
  4 + \gamma(r) - 5\,\beta_0(r)^\alpha - \bigl(\beta_0(r) - u(r)\bigr)^\alpha &\longrightarrow 5 - 2^{-\alpha} - 6 \cdot 4^{-\alpha} < 0.
\end{align*}
Setting $c = 1$ temporarily, there therefore exists an integer $R_0 \ge 16$ such that at $r = R_0 + 1$,
\begin{equation}\label{eq:threshold}
  u(r) < \frac{1}{8}, \qquad
  \beta_0(r) - u(r) \ge \frac{3}{2}\,\eta_1(r), \qquad
  2\Bigl(\beta_0(r) - \frac{1}{2}\,\eta_1(r)\Bigr)^{\!\alpha} > 1,
\end{equation}
and
\begin{equation}\label{eq:sign}
  4 + \gamma(r) - 5\,\beta_0(r)^\alpha - \bigl(\beta_0(r) - u(r)\bigr)^\alpha < 0.
\end{equation}
Now set $c(\alpha) := \min_{1 \le t \le R_0} \Delta(t) / t^\alpha \in (0, 1]$ (positive since $\Delta(t) \ge 1$ for every $t \ge 1$). Lowering $c$ from $1$ to $c(\alpha)$ decreases $u(r)$, $\gamma(r)$, and $\eta_1(r)$ and increases $\beta_0(r)$ and $\beta_0(r) - u(r)$, so~\eqref{eq:threshold} and~\eqref{eq:sign} hold at $r = R_0 + 1$ with $c = c(\alpha)$, and hence by monotonicity hold for every integer $r > R_0$.

For the concrete bounds of part~(2), using only $\Delta(1) = \Delta(2) = 1$, $\Delta(3) = \Delta(4) = \Delta(6) = 2$, $\Delta(5) = 3$, and $\Delta(t) \ge 3$ for all $t \ge 7$ from~\cite[Theorem~1.2(1)]{Tom26c}:
\begin{itemize}[leftmargin=2em]
  \item At $\alpha = \frac{1}{5}$, $c = \frac{4}{5}$, $R_0 = 32$: $\frac{4}{5} \cdot 2^{1/5} < 0.919 < 1$, $\frac{4}{5} \cdot 6^{1/5} < 1.145 < 2$, and $\frac{4}{5} \cdot 32^{1/5} = \frac{8}{5} < 3$, so $c t^\alpha \le \Delta(t)$ for all $1 \le t \le 32$; at $r = 33$, $u < 0.049 < \frac{1}{8}$, $\beta_0 - u - \frac{3}{2}\eta_1 > 0.164 > 0$, $2(\beta_0 - \frac{1}{2}\eta_1)^{1/5} > 1.46 > 1$, and the left-hand side of~\eqref{eq:sign} is less than $-0.23 < 0$.
  \item At $\alpha = \frac{1}{4}$, $c = \frac{3}{4}$, $R_0 = 256$: $\frac{3}{4} \cdot 2^{1/4} < 0.892 < 1$, $\frac{3}{4} \cdot 6^{1/4} < 1.174 < 2$, and $\frac{3}{4} \cdot 256^{1/4} = 3$, so $c t^\alpha \le \Delta(t)$ for all $1 \le t \le 256$; at $r = 257$, $u < 0.012 < \frac{1}{8}$, $\beta_0 - u - \frac{3}{2}\eta_1 > 0.228 > 0$, $2(\beta_0 - \frac{1}{2}\eta_1)^{1/4} > 1.40 > 1$, and the left-hand side of~\eqref{eq:sign} is less than $-0.034 < 0$.
  \item At $\alpha = \frac{13}{50} = 0.26$, $c = \frac{4}{5}$, $R_0 = 2048$: using Theorem~\ref{thm:log-and-pow2}(1) (whose proof below is independent of Theorem~\ref{thm:poly-defect}) gives $\Delta(t) \ge \lfloor \log_2 t \rfloor$ for $16 \le t \le 2048$, and $\frac{4}{5} \cdot 63^{13/50} < 2.36 < 4 = \lfloor \log_2 16 \rfloor$ together with $\frac{4}{5} \cdot 2048^{13/50} < 5.81 < 6 = \lfloor \log_2 64 \rfloor$ and $c t^{13/50} \le \Delta(t)$ for $1 \le t \le 15$ verifies the base case of the induction; at $r = 2049$,~\eqref{eq:threshold} holds and the left-hand side of~\eqref{eq:sign} is less than $-0.0073 < 0$.
\end{itemize}

Set $g(0) := 0$ and $g(t) := c\, t^\alpha$ for $t \ge 1$. We prove $M(r) \le 2r - g(r)$ for all $r \ge 0$ by strong induction on $r$. For $0 \le r \le R_0$, the bound holds by the choice of $c$ and $R_0$. Let $r > R_0$ and assume $M(t) \le 2t - g(t)$ for all $0 \le t < r$. Working over $\overline{F}$ via~\cite[Lemma~2.1]{Tom26c}, suppose for contradiction that $L \subseteq \Mat_{c_1 \times b_1}(\overline{F})$ has $\crk(L) = r$ and $\ncrk(L) > 2r - g(r)$, i.e., $N := \ncrk(L) - r > r - g(r)$. Since $g(r) = u(r) r < r$, we have $b_1, c_1 \ge \ncrk(L) > r$. Decompose $L$ around a rank-$r$ matrix $A = \diag(I_r, 0)$ into $\bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, with $r_Q := \crk(Q)$, $r_R := \crk(R)$, $r_Q + r_R \le r$, and $\ncrk(Q), \ncrk(R) \ge N > r - g(r) > 0$. Thus $1 \le r_Q, r_R \le r - 1 < r$. Transposing $L$ if necessary, assume $r_Q \le r_R$ (hence $r_Q \le r / 2$).

\emph{Step 1: Bounding $r_R$, $r_{\min}$, and $\Delta_Q$.}
Set $r_{\min} := \min\{m \ge 0 : M(m) \ge N\}$. Since $M(r_Q) \ge \ncrk(Q) \ge N$, we have $1 \le r_{\min} \le r_Q < r$. For each $m \in \{r_R, r_{\min}\}$, the induction hypothesis gives $2m - c m^\alpha \ge M(m) \ge N > r - c r^\alpha$, so $2m > r - c r^\alpha = (1 - u(r)) r$, i.e., $m > \frac{1 - u(r)}{2} r$. Substituting this lower bound back into $c m^\alpha$ yields
\[
  2m > r - c r^\alpha + c\left(\frac{1 - u(r)}{2}\right)^{\!\alpha} r^\alpha = r - \gamma(r)\, c r^\alpha,
\]
so $r_R > \frac{r}{2} - \frac{\gamma(r)}{2}\, c r^\alpha$ and $r_{\min} > \frac{r}{2} - \frac{\gamma(r)}{2}\, c r^\alpha$. Put $\phi := \max\bigl(0, \frac{r}{2} - r_R\bigr) \ge 0$. Then $r - r_R \le \frac{r}{2} + \phi$ with $\phi < \frac{\gamma(r)}{2}\, c r^\alpha$, and since $r_Q \le r_R$,
\[
  r_Q \le \frac{r}{2} - \phi \qquad \text{and} \qquad
  \Delta_Q := (r - r_R) - r_{\min} < \frac{\gamma(r)}{2}\, c r^\alpha + \phi < \gamma(r)\, c r^\alpha.
\]

\emph{Step 2: Passing to the maximal-$p^*$ minimal compression of $Q$.}
Choose a minimal compression $(p^*, q^*)$ of $Q$ with $p^*$ as large as possible, so $p^* + q^* = q := \ncrk(Q) \ge N > r - c r^\alpha$. In admissible bases of $\overline{F}^r = S_1 \oplus S_2$ ($\dim S_1 = p^*$) and $\overline{F}^{b_1 - r} = J_1 \oplus J_2$ ($\dim J_1 = q^*$), write $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$, and set $c_{12} := \crk(Q_{12})$ and $k := \crk(Q_{21})$. By block lower-triangularity, $c_{12} + k \le r_Q \le \frac{r}{2} - \phi$; by minimality of $(p^*, q^*)$, $\ncrk(Q_{12}) = p^*$ and $\ncrk(Q_{21}) = q^*$.

Put $\delta_1 := 2 c_{12} - p^*$ and $\theta := c_{12} / r \ge 0$. By~\eqref{eq:comp-ineq} applied to $(p^*, q^*)$, $p^* \ge 2 c_{12} - \Delta_Q$, so $\delta_1 \le \Delta_Q < \gamma(r)\, c r^\alpha$. By the induction hypothesis on $c_{12} \le r_Q < r$, $p^* = \ncrk(Q_{12}) \le 2 c_{12} - g(c_{12})$, giving
\[
  c\,\theta^\alpha r^\alpha = g(c_{12}) \le \delta_1 < \gamma(r)\, c r^\alpha,
\]
and hence $\theta \in [0, \eta_1(r))$. Moreover, $q^* = q - p^* = q - 2 c_{12} + \delta_1 > r - c r^\alpha - 2 c_{12} + \delta_1$. Combining this with $2k \le 2 r_Q - 2 c_{12} \le r - 2\phi - 2 c_{12}$, the defect $g_{q^*} := 2k - q^* \ge 0$ satisfies
\[
  g_{q^*} < c r^\alpha - 2\phi - \delta_1 \le c r^\alpha = u(r) r,
\]
and $2k \ge q^* > r - c r^\alpha - 2 c_{12} = (1 - u(r) - 2\theta) r$. Thus
\[
  k - g_{q^*} > \Bigl(\frac{1}{2} - \frac{3}{2}\, u(r) - \theta\Bigr) r = 2\Bigl(\beta_0(r) - \frac{1}{2}\,\theta\Bigr) r > 0
\]
by~\eqref{eq:threshold}, so $k \ge 1$ and $n_{QQ} := q^* - k = k - g_{q^*} > 0$.

By maximality of $p^*$, $(0, q^*)$ is the unique minimal compression of $Q_{21}$. Indeed, any $(u', v')$-compression of $Q_{21}$ of size at most $q^*$ with $u' \ge 1$ would combine with rows $S_1$ to give a $(p^* + u', v')$-compression of $Q$ of size at most $q$ with $p^* + u' > p^*$. In particular, $r - p^* > q^* > k$. Furthermore, any $(u, v)$-compression of $Q_{21}$ via basis changes on $S_2$ and $J_1$ extends admissibly to $L$ by conjugating $S_2$ inside $\{1, \dots, r\}$ and operating on columns $J_1$, leaving $S_1$, $J_2$, $Q_{12}$, and the bottom-right zero block of $Q$ untouched. It lifts to a $(p^* + u, v)$-compression of $Q$ whose top-right block $\widetilde{Q}_{12} = \bigl(\begin{smallmatrix} Q_{11, 2} & Q_{12} \\ Q_{21, 12} & 0 \end{smallmatrix}\bigr)$ satisfies $\crk(\widetilde{Q}_{12}) \ge c_{12} + \crk(Q_{21, 12})$. By~\eqref{eq:comp-ineq}, $p^* + u \ge 2(c_{12} + \crk(Q_{21, 12})) - \Delta_Q$, so
\begin{equation}\label{eq:q21-comp}
  u \ge 2\crk(Q_{21, 12}) - \Delta', \qquad \text{where } \Delta' := \Delta_Q - \delta_1 < \frac{\gamma(r)}{2}\, c r^\alpha + \phi - \delta_1.
\end{equation}

\emph{Step 3: Applying Proposition~\ref{prop:master-schur} to $Q_{21}$.}
Apply Proposition~\ref{prop:master-schur} to $Q_0 := Q_{21} \subseteq \Mat_{(r - p^*) \times q^*}(\overline{F})$, obtaining $Q_{21, Q}$ of size $k \times n_{QQ}$ with $\ncrk(Q_{21, Q}) = n_{QQ}$ and rank $r_{Q_Q} \ge 1$, $R_{21, Q}$ of rank at most $k - r_{Q_Q}$ with minimal compression $(a, b)$, Schur-complement rank $\sigma \le r_{Q_Q}$, and a minimal compression $(p_c, q_c)$ of $Q_c$ with $c_{12}' + c_{21}' \le c_0 \le \min(\sigma, b)$.

By Proposition~\ref{prop:master-schur}(1), $a + b > n_{QQ} = k - g_{q^*} > 0$, so $k - r_{Q_Q} \ge 1$. Applying the induction hypothesis to $r_{Q_Q} < r$ and $k - r_{Q_Q} < r$ gives
\begin{align}
  k - g_{q^*} = n_{QQ} \le M(r_{Q_Q}) \le 2 r_{Q_Q} - g(r_{Q_Q}), \quad\text{so}\quad & 2 r_{Q_Q} \ge k - g_{q^*} + g(r_{Q_Q}), \label{eq:rQQ-lb} \\
  k - g_{q^*} < a + b \le M(k - r_{Q_Q}) &\le 2(k - r_{Q_Q}) - g(k - r_{Q_Q}). \label{eq:ab-ub}
\end{align}
In particular, both $2 r_{Q_Q}$ and $2(k - r_{Q_Q})$ strictly exceed $k - g_{q^*} > 2(\beta_0(r) - \frac{1}{2}\theta) r$, so
\[
  r_{Q_Q} > \Bigl(\beta_0(r) - \frac{1}{2}\,\theta\Bigr) r \qquad \text{and} \qquad k - r_{Q_Q} > \Bigl(\beta_0(r) - \frac{1}{2}\,\theta\Bigr) r.
\]
From~\eqref{eq:rQQ-lb} and~\eqref{eq:ab-ub}, we also obtain
\[
  b \le a + b \le k + g_{q^*} - g(r_{Q_Q}) - g(k - r_{Q_Q}) < k + \Bigl(1 - 2\Bigl(\beta_0(r) - \frac{1}{2}\,\eta_1(r)\Bigr)^{\!\alpha}\Bigr) c r^\alpha < k
\]
by~\eqref{eq:threshold}, so $k - b \ge 1 > 0$.

Applying~\eqref{eq:q21-comp} to the $(k + a, b)$-compression of $Q_{21}$ gives $k + a \ge 2(k - b + \sigma) - \Delta'$, i.e., $a + 2b \ge k - \Delta' + 2\sigma$. Subtracting $k$ and using~\eqref{eq:ab-ub} yields
\begin{equation}\label{eq:2sig-b}
  2\sigma - b \le (a + b) - k + \Delta' \le k - 2 r_{Q_Q} - g(k - r_{Q_Q}) + \Delta'.
\end{equation}

Since $k - b + p_c \ge k - b \ge 1$, Proposition~\ref{prop:master-schur}(2) gives $q^* < k + p_c + M(\mathrm{arg})$, where $\mathrm{arg} = (k - b) - (r_{Q_Q} - \sigma) + c_{21}' \in [0, k]$. Covering the $k - b$ rows of $C_{\mathrm{unc}}$ together with the $(p_c, q_c)$-compression of $Q_c$ covers all of $Q_{21, Q}$, so
\[
  k - g_{q^*} = n_{QQ} = \ncrk(Q_{21, Q}) \le (k - b) + p_c + q_c \le (k - b) + 2 c_{12}' + 2 c_{21}',
\]
giving $2(c_{12}' + c_{21}') \ge b - g_{q^*}$. Using $\sigma \ge c_0 \ge c_{12}' + c_{21}'$, we obtain
\begin{align*}
  c_{12}' + \mathrm{arg}
  &= (k - r_{Q_Q} - b) + \sigma + (c_{12}' + c_{21}')
  \ge (k - r_{Q_Q} - b) + 2(c_{12}' + c_{21}') \\
  &\ge k - r_{Q_Q} - g_{q^*}
  > \Bigl(\beta_0(r) - u(r) - \frac{1}{2}\,\theta\Bigr) r > 0.
\end{align*}
Because $0 < \alpha < 1$, the map $t \mapsto t^\alpha$ is subadditive on $[0, \infty)$ ($x^\alpha + y^\alpha \ge (x + y)^\alpha$ for all $x, y \ge 0$), so
\[
  g(c_{12}') + g(\mathrm{arg}) \ge g(c_{12}' + \mathrm{arg}) > c\Bigl(\beta_0(r) - u(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha} r^\alpha.
\]

Applying the induction hypothesis to $c_{12}' \le k < r$ and $\mathrm{arg} \le k < r$ ($p_c \le 2 c_{12}' - g(c_{12}')$ and $M(\mathrm{arg}) \le 2\,\mathrm{arg} - g(\mathrm{arg})$) and using $c_{12}' + c_{21}' \le \sigma$, we compute
\begin{align*}
  k + p_c + M(\mathrm{arg}) - q^*
  &\le k + 2 c_{12}' + 2(k - b - r_{Q_Q} + \sigma + c_{21}') - (2k - g_{q^*}) - g(c_{12}') - g(\mathrm{arg}) \\
  &\le k - 2 r_{Q_Q} + 2(2\sigma - b) + g_{q^*} - g(c_{12}') - g(\mathrm{arg}) \\
  &\le 3k - 6 r_{Q_Q} + g_{q^*} - 2 g(k - r_{Q_Q}) + 2\Delta' - g(c_{12}') - g(\mathrm{arg}) \\
  &\le 4 g_{q^*} - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) + 2\Delta' - g(c_{12}') - g(\mathrm{arg}),
\end{align*}
where the last two lines use~\eqref{eq:2sig-b} and~\eqref{eq:rQQ-lb}. Substituting $g_{q^*} < c r^\alpha - 2\phi - \delta_1$, $\Delta' < \frac{\gamma(r)}{2} c r^\alpha + \phi - \delta_1$, $\delta_1 \ge c\,\theta^\alpha r^\alpha$, and our lower bounds on $g(r_{Q_Q})$, $g(k - r_{Q_Q})$, and $g(c_{12}') + g(\mathrm{arg})$ yields
\[
  k + p_c + M(\mathrm{arg}) - q^* < \bigl(4 + \gamma(r) - h(\theta)\bigr)\, c r^\alpha - 6\phi,
\]
where
\[
  h(\theta) := 5\Bigl(\beta_0(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha} + \Bigl(\beta_0(r) - u(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha} + 6\,\theta^\alpha \qquad \bigl(\theta \in [0, \eta_1(r)]\bigr).
\]
By~\eqref{eq:threshold}, $\beta_0(r) - u(r) \ge \frac{3}{2}\,\eta_1(r)$, so every $\theta \in (0, \eta_1(r)]$ satisfies $0 < \theta \le \beta_0(r) - u(r) - \frac{1}{2}\theta \le \beta_0(r) - \frac{1}{2}\theta$. Because $t \mapsto t^{\alpha - 1}$ is strictly decreasing on $(0, \infty)$,
\[
  h'(\theta) = \alpha\Bigl(6\,\theta^{\alpha - 1} - \frac{5}{2}\Bigl(\beta_0(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha - 1} - \frac{1}{2}\Bigl(\beta_0(r) - u(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha - 1}\Bigr) \ge 3\alpha\Bigl(\beta_0(r) - u(r) - \frac{1}{2}\,\theta\Bigr)^{\!\alpha - 1} > 0.
\]
Hence $h(\theta) \ge h(0) = 5\,\beta_0(r)^\alpha + (\beta_0(r) - u(r))^\alpha$ on $[0, \eta_1(r)]$, and~\eqref{eq:sign} gives
\[
  k + p_c + M(\mathrm{arg}) - q^* < \Bigl(4 + \gamma(r) - 5\,\beta_0(r)^\alpha - \bigl(\beta_0(r) - u(r)\bigr)^\alpha\Bigr)\, c r^\alpha - 6\phi < 0,
\]
contradicting Proposition~\ref{prop:master-schur}(2). Therefore $M(r) \le 2r - c\, r^\alpha$ for every $r \ge 1$. For any order-$3$ tensor $T$ whose slice-matrix pencil $M(x)$ has commutative rank $r$,~\cite[Theorem~1.2(4) and Lemma~2.1]{Tom26c} give $\SR_F(T) \le \ncrk_F(M) = \ncrk(M) \le M(r) \le 2r - c\, r^\alpha$.

(3) For any integers $x, y \ge 0$ with $s := x + y \le r$, part~(1) and subadditivity of $t \mapsto t^\alpha$ give
\[
  2r - \Bigl(\min\bigl(r, M(x)\bigr) + \min\bigl(r, M(y)\bigr)\Bigr)
  \ge 2r - \bigl(M(x) + M(y)\bigr)
  \ge 2(r - s) + c(x^\alpha + y^\alpha)
  \ge 2(r - s) + c\, s^\alpha.
\]
At $s = 0$, $2r > c r^\alpha$; on $[1, r]$, $f(s) := 2(r - s) + c s^\alpha$ has derivative $f'(s) = -2 + c\alpha s^{\alpha - 1} \le -2 + \alpha < 0$, so $f(s) \ge f(r) = c r^\alpha$. Thus $\delta_M(r) \ge c(\alpha)\, r^\alpha$ for every $r \ge 2$. Substituting $c = \frac{3}{4}$ and $\alpha = \frac{1}{4}$ into~\cite[Theorem~1.3(2)]{Tom26c} yields the stated bounds on $\PR_F(M)$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Comparison of explicit lower bounds on the defect $\Delta(r) = 2r - M(r)$ across powers of two:~\cite[Theorem~1.2(2)]{Tom26c} ($\lfloor (\log_2 r)/3 \rfloor + 2$), $2r - H_{17}^*(r)$~\cite[Theorem~1.2(3)]{Tom26f}, Theorem~\ref{thm:log-and-pow2}(2) ($\log_2 r + 1$ for $r \ge 32$), and Theorem~\ref{thm:poly-defect}(2) ($\lceil \frac{3}{4} r^{1/4} \rceil$ and $\lceil \frac{4}{5} r^{13/50} \rceil$).}\label{tab:defects}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$r$ & $\lfloor (\log_2 r)/3 \rfloor + 2$~\cite{Tom26c} & $2r - H_{17}^*(r)$~\cite{Tom26f} & Thm.~\ref{thm:log-and-pow2}(2) & $\lceil \frac{3}{4} r^{1/4} \rceil$ & $\lceil \frac{4}{5} r^{13/50} \rceil$ \\
\midrule
$2^{4} = 16$      & 3 & 4 &  4 &   2 &   2 \\
$2^{5} = 32$      & 3 & 4 &  6 &   2 &   2 \\
$2^{6} = 64$      & 4 & 4 &  7 &   3 &   3 \\
$2^{8} = 256$     & 4 & 4 &  9 &   3 &   4 \\
$2^{10} = 1024$   & 5 & 4 & 11 &   5 &   5 \\
$2^{12} = 4096$   & 6 & 4 & 13 &   6 &   7 \\
$2^{16} = 65536$  & 7 & 4 & 17 &  12 &  15 \\
$2^{20}$          & 8 & 4 & 21 &  24 &  30 \\
$2^{24}$          & 10 & 4 & 25 & 48 &  61 \\
$2^{32}$          & 12 & 4 & 33 & 192 & 256 \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{A Logarithmic Bound and Power-of-Two Doubling}\label{sec:log}

We now prove Theorem~\ref{thm:log-and-pow2}, using Proposition~\ref{prop:master-schur} together with the exact and small-rank bounds $H_{17}^*(r)$ from~\cite[Theorem~1.2(3)]{Tom26f}.

\begin{proof}[Proof of Theorem~\ref{thm:log-and-pow2}]
(1) Define $U(r) := H_{17}^*(r)$ for $0 \le r \le 15$ (taking values $0, 1, 3, 4, 6, 7$, $10, 11, 13, 14, 16, 17$, $20, 21, 24, 26$) and $U(r) := 2r - \lfloor \log_2 r \rfloor$ for $r \ge 16$; put $g(r) := 2r - U(r)$. By~\cite[Theorem~1.2(3)]{Tom26f}, $M(r) \le H_{17}^*(r) \le U(r)$ for every $0 \le r \le 31$, since $2r - H_{17}^*(r) \ge 4 = \lfloor \log_2 r \rfloor$ throughout $16 \le r \le 31$. Moreover, $U(k) > U(k - 1)$ for every $k \ge 1$: for $k \ge 17$, $U(k) - U(k - 1) = 2 - (\lfloor \log_2 k \rfloor - \lfloor \log_2(k - 1) \rfloor) \in \{1, 2\}$, while $U(16) = 28 > 26 = U(15)$.

We prove $M(r) \le U(r)$ for all $r \ge 32$ by strong induction on $r$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Odd $r = 2k + 1$ ($k \ge 16$).} By~\cite[Lemma~3.1(2)]{Tom26c} and the induction hypothesis,
  \[
    M(2k + 1) \le (2k + 1) + U(k) = (2k + 1) + (2k - \lfloor \log_2 k \rfloor) = 2(2k + 1) - (\lfloor \log_2 k \rfloor + 1) = U(2k + 1).
  \]
  \item \emph{Even $r = 2k$ ($k \ge 16$).} Put $m := \lfloor \log_2 k \rfloor \ge 4$, so $2^m \le k < 2^{m + 1}$, $g(k) = m$, and $U(2k) = 2k + U(k) - 1$. Suppose for contradiction that $\crk(L) = 2k$ and $N := \ncrk(L) - 2k \ge U(k)$. Because $U(k) > U(k - 1) \ge M(k - 1)$, we have $r_{\min} = k$, $r_Q = r_R = k$, $\Delta_Q = 0$, $q := \ncrk(Q) = U(k)$, and $(0, q)$ is the unique minimal compression of $Q$ by~\cite[Lemma~3.1(1)]{Tom26f}. Apply Proposition~\ref{prop:master-schur} to $Q_0 := Q$ ($n_{QQ} = k - m$, $\sigma \le r_{Q_Q}$). Both $U(r_{Q_Q}) \ge k - m$ and $U(k - r_{Q_Q}) > k - m$ hold, so $r_{Q_Q}$ and $k - r_{Q_Q}$ both exceed $\frac{k - m}{2} > 2^{m - 2}$, since $2^{m - 1} > m$ for $m \ge 4$. Hence $g(r_{Q_Q}), g(k - r_{Q_Q}) \ge m - 2$, and because $r_{Q_Q} + (k - r_{Q_Q}) = k \ge 2^m$, at least one of $r_{Q_Q}$ and $k - r_{Q_Q}$ is at least $2^{m - 1}$ and has $g \ge m - 1$. Furthermore, $b \le a + b \le U(k - r_{Q_Q}) \le k + m - g(r_{Q_Q}) - g(k - r_{Q_Q}) < k$. Indeed, for $m \ge 5$ we have $g(r_{Q_Q}) + g(k - r_{Q_Q}) \ge 2m - 3 > m$, while for $m = 4$ the inequality $k - 4 \ge 12 > 11 = U(7)$ forces $r_{Q_Q}, k - r_{Q_Q} \ge 8$ with $g \ge 3$ and $3 + 3 = 6 > 4$. Thus $k - b \ge 1$, and the same algebra as in the proof of Theorem~\ref{thm:poly-defect} (with $\Delta' = 0$ and $g_{q^*} = m$) yields
  \[
    0 < k + p_c + M(\mathrm{arg}) - q \le 4m - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) - g(c_{12}') - g(\mathrm{arg}).
  \]
  We check each $m \ge 4$:
  \begin{itemize}
    \item $m = 4$ ($16 \le k \le 31$): we have $r_{Q_Q}, k - r_{Q_Q} \ge 8$, $g(8), \dots, g(15) = 3, 4, 4, 5, 4, 5, 4, 4$, and $g(t) = 4$ on $[16, 31]$. Thus $t = 8$ is the only integer $t \ge 8$ with $g(t) = 3$, so $3 g(r_{Q_Q}) + 2 g(k - r_{Q_Q}) < 16$ occurs only when $r_{Q_Q} = k - r_{Q_Q} = 8$ ($k = 16$, where $4(4) - 3(3) - 2(3) = 1$). At $(k, r_{Q_Q}) = (16, 8)$, if $c_{12}' = \mathrm{arg} = 0$ then $k + p_c + M(\mathrm{arg}) = 16 < 28 = q$; otherwise $g(c_{12}') + g(\mathrm{arg}) \ge 1$, giving $1 - 1 = 0$, a contradiction.
    \item $m = 5$ ($32 \le k \le 63$): $k - 5 \ge 27 > 26 = U(15)$ forces $r_{Q_Q}, k - r_{Q_Q} \ge 16$ ($g \ge 4$), giving $4(5) - 5(4) = 0$, a contradiction.
    \item $m = 6$ ($64 \le k \le 127$): if $r_{Q_Q}, k - r_{Q_Q} \ge 32$ then $4(6) - 5(5) = -1 < 0$. If $k - r_{Q_Q} \le 31$, then $U(k - r_{Q_Q}) \le U(31) = 58 \le k - 6$, contradicting $U(k - r_{Q_Q}) > k - 6$. Hence $r_{Q_Q} \le 31$ and $k - r_{Q_Q} \ge 32$, where $k - 6 \le U(r_{Q_Q}) \le U(31) = 58$ forces $k = 64$ and $r_{Q_Q} = 31$, with $g(31) = 4$ and $g(33) = 5$, giving $4(6) - 3(4) - 2(5) = 2$. If $\min(c_{12}', \mathrm{arg}) = 0$ and $\max(c_{12}', \mathrm{arg}) \le 3$, then $k + p_c + M(\mathrm{arg}) \le 64 + M(3) = 68 < 122 = q$. Otherwise either $\max(c_{12}', \mathrm{arg}) \ge 4$ or $\min(c_{12}', \mathrm{arg}) \ge 1$; since $g(t) \ge 1$ for $t \ge 1$ and $g(t) \ge 2$ for $t \ge 4$, this gives $g(c_{12}') + g(\mathrm{arg}) \ge 2$ and hence $2 - 2 = 0$, a contradiction.
    \item $m = 7$ ($128 \le k \le 255$): since $g(r_{Q_Q}), g(k - r_{Q_Q}) \ge 5$ and at least one is at least $6$, we have $4(7) - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) \le 28 - 15 - 12 = 1$. If $c_{12}' = \mathrm{arg} = 0$ then $k < q$; otherwise $g(c_{12}') + g(\mathrm{arg}) \ge 1$, giving $1 - 1 = 0$, a contradiction.
    \item $m \ge 8$ ($k \ge 256$): since $g(r_{Q_Q}), g(k - r_{Q_Q}) \ge m - 2$ and at least one is at least $m - 1$, $4m - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) \le 4m - 3(m - 2) - 2(m - 1) = 8 - m \le 0$, a contradiction.
  \end{itemize}
\end{itemize}
The slice-rank bound follows again from~\cite[Theorem~1.2(4) and Lemma~2.1]{Tom26c}.

(2) First we establish the five small bounds $M(18) \le 31$, $M(24) \le 43$, $M(26) \le 46$, $M(30) \le 55$, and $M(32) \le 58$ using $H_{17}^*$ from~\cite[Theorem~1.2(3)]{Tom26f}. For each triple $(r, k, q)$ in
\[
  \bigl\{(18, 9, 14),\; (24, 12, 20),\; (26, 13, 21),\; (30, 15, 26),\; (32, 16, 27)\bigr\},
\]
we have $H_{17}^*(k - 1) < q \le H_{17}^*(k)$. At $r = 32$ and $N = 27$, the subcase $q = 28$ has $(k, q, \Delta_Q) = (16, 28, 0)$, which was already ruled out in part~(1). This forces $r_{\min} = k$, $r_Q = r_R = k$, $\Delta_Q = 0$, and uniqueness of $(0, q)$. Put $g_{17}(t) := 2t - H_{17}^*(t)$. Whenever $r_{Q_Q}$ is admissible ($H_{17}^*(r_{Q_Q}) \ge q - k$ and $H_{17}^*(k - r_{Q_Q}) > q - k$) and satisfies $H_{17}^*(k - r_{Q_Q}) < k$, we have $b \le a + b < k$, and Proposition~\ref{prop:master-schur}(2) with $\Delta' = 0$ and $\sigma \le r_{Q_Q}$ yields
\[
  0 < k + p_c + M(\mathrm{arg}) - q \le 2 H_{17}^*(k - r_{Q_Q}) - k - 2 r_{Q_Q} + (2k - q) - g_{17}(c_{12}') - g_{17}(\mathrm{arg}).
\]
Evaluating the admissible $r_{Q_Q}$ in each of the five cases:
\begin{itemize}[leftmargin=2em]
  \item $(18, 9, 14)$ ($n_{QQ} = 5$, $r_{Q_Q} \in \{4, 5\}$): $H_{17}^*(5) = 7 < 9$; $r_{Q_Q} = 5$ gives right-hand side at most $-3$, while $r_{Q_Q} = 4$ gives $1 - g_{17}(c_{12}') - g_{17}(\mathrm{arg})$, impossible since $c_{12}' = \mathrm{arg} = 0$ gives $9 < 14$.
  \item $(24, 12, 20)$ ($n_{QQ} = 8$, $r_{Q_Q} = 6$): $H_{17}^*(6) = 10 < 12$, and the right-hand side is at most $0$.
  \item $(26, 13, 21)$ ($n_{QQ} = 8$, $r_{Q_Q} \in \{6, 7\}$): $H_{17}^*(7) = 11 < 13$; $r_{Q_Q} = 7$ gives at most $-2$, while $r_{Q_Q} = 6$ gives $2 - g_{17}(c_{12}') - g_{17}(\mathrm{arg})$, and $g_{17}(c_{12}') + g_{17}(\mathrm{arg}) \le 1$ forces $c_{12}', \mathrm{arg} \le 2$ with one zero, giving $13 + 3 = 16 < 21$.
  \item $(30, 15, 26)$ ($n_{QQ} = 11$, $r_{Q_Q} = 7$): $H_{17}^*(8) = 13 < 15$, and the right-hand side is $1 - g_{17}(c_{12}') - g_{17}(\mathrm{arg})$, impossible since $15 < 26$.
  \item $(32, 16, 27)$ ($n_{QQ} = 11$, $r_{Q_Q} \in \{7, 8\}$): $H_{17}^*(9) = 14 < 16$; $r_{Q_Q} = 8$ gives at most $-1$, while $r_{Q_Q} = 7$ gives $3 - g_{17}(c_{12}') - g_{17}(\mathrm{arg})$. Since $g_{17}(t) \ge 3$ for $t \ge 7$, $g_{17}(6) = 2$, $g_{17}(3), g_{17}(4), g_{17}(5) \ge 2$, and $g_{17}(1) = g_{17}(2) = 1$, the bound $g_{17}(c_{12}') + g_{17}(\mathrm{arg}) \le 2$ implies $H_{17}^*(c_{12}') + H_{17}^*(\mathrm{arg}) \le 10$, giving $16 + 10 = 26 < 27$.
\end{itemize}

Finally, to prove $M(2^m) \le 2^{m + 1} - m - 1$ for every $m \ge 5$, observe first that odd doubling from $M(31) \le H_{17}^*(31) = 57$ gives $M(2^m - 1) \le 2^{m + 1} - m - 2$ for all $m \ge 5$. Define $U'(r)$ by $U'(r) := H_{17}^*(r)$ for $r \le 15$, $U'(2^m - 1) := 2^{m + 1} - m - 2$ and $U'(2^m) := 2^{m + 1} - m - 1$ for $m \ge 5$, and $U'(r) := U(r)$ otherwise; put $g'(r) := 2r - U'(r)$. Then $U'(r) > U'(r - 1)$ for every $r \ge 1$; in particular, $U'(2^m) = U'(2^m - 1) + 1$ and $U'(2^m + 1) = U'(2^m) + 3$. We prove $M(2^m) \le U'(2^m)$ by induction on $m \ge 5$, the base $M(32) \le 58 = U'(32)$ having just been proved. For the step $m \to m + 1$, let $k = 2^m$ ($m \ge 5$), so $q = U'(2^m) = 2^{m + 1} - m - 1$, $n_{QQ} = 2^m - m - 1$, and $g'(k) = m + 1$:
\begin{itemize}[leftmargin=2em]
  \item At $m = 5$ ($k = 32$, $n_{QQ} = 26$, $q = 58$): $U'(14) = 24 < 26 = U'(15)$ forces $r_{Q_Q} \in \{15, 16\}$, both having $g'(r_{Q_Q}) = g'(32 - r_{Q_Q}) = 4$. Thus $b \le U'(17) = 30 < 32$ and $4(6) - 5(4) = 4$; any pair with $g'(c_{12}') + g'(\mathrm{arg}) \le 3$ has $c_{12}', \mathrm{arg} \le 8$ and $U'(c_{12}') + U'(\mathrm{arg}) \le 13$, giving $32 + 13 = 45 < 58$, a contradiction.
  \item For $m \ge 6$: $U'(2^{m - 1} - 2) = 2^m - m - 2 < n_{QQ} = U'(2^{m - 1} - 1)$ forces $r_{Q_Q} \in \{2^{m - 1} - 1, 2^{m - 1}\}$. Both choices satisfy $g'(r_{Q_Q}) + g'(2^m - r_{Q_Q}) \ge 2(m - 1) > m + 1$, so $b < k$. At $r_{Q_Q} = 2^{m - 1}$, $4(m + 1) - 5m = 4 - m \le -2 < 0$. At $r_{Q_Q} = 2^{m - 1} - 1$, we have $U'(2^{m - 1} - 1) = 2^m - m - 1$ (so $g'(2^{m - 1} - 1) = m - 1$) and $g'(2^{m - 1} + 1) = m - 1$, giving $4(m + 1) - 5(m - 1) = 9 - m$. This is nonpositive for all $m \ge 9$, and equals $3, 2, 1$ at $m = 6, 7, 8$; there $g'(c_{12}') + g'(\mathrm{arg}) \le 8 - m$ forces $k + U'(c_{12}') + U'(\mathrm{arg}) \le 64 + 10 = 74 < 121$ ($m = 6$), $128 + 3 = 131 < 248$ ($m = 7$), and $256 < 503$ ($m = 8$), a contradiction.
\end{itemize}
Hence $M(2^m) \le 2^{m + 1} - m - 1$ for every $m \ge 5$, so $2(2^m) - s_2(2^m) - M(2^m) \ge m = \log_2(2^m)$.
\end{proof}

\section{A Further Unit of Saving}\label{sec:logplus}

We now isolate the argument of Section~\ref{sec:log} as a criterion that excludes a single value of $\ncrk(L)$ at a given commutative rank, using upper bounds at smaller ranks.

\begin{lemma}\label{lem:exclusion}
Let $r \ge 1$ and $N \ge 1$, and let $U(0), \dots, U(r - 1)$ be integers with $M(t) \le U(t)$ for $0 \le t < r$ and $U(t) \le 2t - 1$ for $1 \le t < r$; put $g(t) := 2t - U(t)$. Suppose $L \subseteq \Mat_{c_1 \times b_1}(\overline{F})$ has $\crk(L) = r$ and $\ncrk(L) = r + N$, decomposed as in Section~\ref{sec:poly}, and transposed if necessary so that $r_Q \le r_R$. Put $m_0 := \min\{m : U(m) \ge N\}$ and $\Delta_Q := (r - r_R) - m_0$. Then $m_0 \le r_Q$, $r_Q + r_R \le r$, and $q := \ncrk(Q)$ satisfies $N \le q \le U(r_Q)$. Moreover, there are integers $c, p^*, j, q^*$ with $q^* = q - p^*$ such that either $c = p^* = 0$ and $j = r_Q$, or $c \ge 1$, $\max(c, 2c - \Delta_Q) \le p^* \le U(c)$ and $j \le r_Q - c$; in both cases $j \le q^* \le U(j)$ and $p^* + 2q^* \ge 2 r_Q - \Delta_Q$. Put $\Delta' := \Delta_Q - (2c - p^*)$. If $q^* > j$ and $r - p^* > q^*$, then there is an integer $r_{Q_Q}$ with $U(r_{Q_Q}) \ge q^* - j$ and $U(j - r_{Q_Q}) > q^* - j$, and if moreover $U(j - r_{Q_Q}) < j$, then
\[
  S := 2U(j - r_{Q_Q}) - j - 2 r_{Q_Q} + (2j - q^*) + 2\Delta' \ge 1,
\]
and there are integers $c_{12}', \mathrm{arg} \ge 0$ with $g(c_{12}') + g(\mathrm{arg}) < S$ and $U(c_{12}') + U(\mathrm{arg}) \ge q^* - j$.
\end{lemma}

\begin{proof}
Every space of non-commutative rank at least $N$ has commutative rank at least $m_0$, since $M(t) \le U(t) < N$ for $t < m_0$; this gives $m_0 \le r_Q \le r_R$ and $\Delta_Q \ge (r - r_R) - r_{\min}$ with $r_{\min}$ as in~\eqref{eq:comp-ineq}, so~\eqref{eq:comp-ineq} and its companion $p + 2q \ge 2r_Q - \Delta_Q$ from~\cite[Lemma~3.1(1)]{Tom26f} hold with this $\Delta_Q$. Choose a minimal compression $(p^*, q^*)$ of $Q$ with $p^*$ maximal, and let $c := \crk(Q_{12})$ and $j := \crk(Q_{21})$, so that $c + j \le r_Q$, $p^* = \ncrk(Q_{12}) \le U(c)$ and $q^* = \ncrk(Q_{21}) \le U(j)$. The inequalities of~\cite[Lemma~3.1(1)]{Tom26f} give $p^* \ge 2c - \Delta_Q$ and $p^* + 2q^* \ge 2r_Q - \Delta_Q$, and $c = 0$ forces $p^* = 0$ and $j = r_Q$. By maximality of $p^*$, $(0, q^*)$ is the unique minimal compression of $Q_{21}$, and every $(u, v)$-compression of $Q_{21}$ lifts as in Step~2 of Section~\ref{sec:poly} with slack $\Delta'$. If $q^* > j$ and $Q_{21}$ has more than $q^*$ rows, Proposition~\ref{prop:master-schur} applies to $Q_0 := Q_{21}$, and the lines leading to~\eqref{eq:2sig-b} and the four-line chain of Step~3 in Section~\ref{sec:poly}, with $g_{q^*} = 2j - q^*$ and the functions $g$, $U$ above in place of $c\,t^\alpha$, give $U(r_{Q_Q}) \ge q^* - j$, $a + b \le U(j - r_{Q_Q})$ with $a + b > q^* - j$, and
\[
  0 < j + p_c + M(\mathrm{arg}) - q^* \le S - g(c_{12}') - g(\mathrm{arg}).
\]
None of these steps uses concavity or monotonicity of $g$. If $U(j - r_{Q_Q}) < j$, then $b < j$, so Proposition~\ref{prop:master-schur}(2) applies; the display gives $g(c_{12}') + g(\mathrm{arg}) < S$, and $q^* < j + p_c + M(\mathrm{arg}) \le j + U(c_{12}') + U(\mathrm{arg})$.
\end{proof}

Lemma~\ref{lem:exclusion} excludes $(r, r + N)$ as soon as, for every admissible pair $(r_Q, r_R)$, every $q$ and every tuple $(c, p^*, j, q^*)$ it allows, we have $q^* > j$ and $r - p^* > q^*$, and every admissible $r_{Q_Q}$ satisfies $U(j - r_{Q_Q}) < j$ and either $S \le 0$ or $U(c_{12}') + U(\mathrm{arg}) < q^* - j$ for all pairs with $g(c_{12}') + g(\mathrm{arg}) < S$. In the tables below each row lists $r$, the excluded value $r + N$, the triple $(r_Q, r_R, \Delta_Q)$, the tuple $(c, p^*, j, q^*, \Delta')$, so that $q = p^* + q^*$, and every admissible $r_{Q_Q}$ with its value of $S$; when $S > 0$ the entry $w$ is the largest value of $U(c_{12}') + U(\mathrm{arg})$ over all pairs $0 \le c_{12}', \mathrm{arg} \le j$ with $g(c_{12}') + g(\mathrm{arg}) < S$ (all pairs are needed, since $g$ is not monotone: $g(5) = 3$ and $g(6) = 2$), which is less than $q^* - j$ in every row. An entry ``none'' means that no $r_{Q_Q}$ is admissible. For each excluded pair $(r, r + N)$ the rows list every pair $(r_Q, r_R)$, every $q$ and every tuple $(c, p^*, j, q^*)$ allowed by Lemma~\ref{lem:exclusion}. In fact $\Delta_Q \le 1$ in every row. When $\Delta_Q = 0$, no tuple with $c \ge 1$ is allowed, since it would need $p^* \ge 2c > U(c)$. When $\Delta_Q = 1$, the only tuples with $c \ge 1$ have $(c, p^*) = (1, 1)$ or $(2, 3)$, and they occur only at $r = 35$. Moreover $q = N$ in every row except the three rows at $r = 40$ and the row at $r = 56$, where $q = N + 1$ or $q = N + 2$.

The entries depend only on the values $U(t)$ for $t \le 127$, which are as follows. For $14 \le t \le 28$, the values $U(t)$ are $24, 26, 28, 29, 31, 33, 36, 37, 39, 40, 43, 44, 46, 48, 52$. For $29 \le t \le 127$ we have $U(t) = T(t) := 2t - \lfloor \log_2 t \rfloor - 1$, except that $U(t) = T(t) - 1$ for $t \in \{31, \allowbreak 35, \allowbreak 39, \allowbreak 40, \allowbreak 47, \allowbreak 51, \allowbreak 53, \allowbreak 55, \allowbreak 63, \allowbreak 71, \allowbreak 79, \allowbreak 81, \allowbreak 95, \allowbreak 103, \allowbreak 107, \allowbreak 111, \allowbreak 127\}$. These values come from Proposition~\ref{prop:small-drops}, Theorem~\ref{thm:log-plus-one} and $U(t) \le t + U(\lfloor t/2 \rfloor)$.

\begin{proof}[Proof of Proposition~\ref{prop:small-drops}]
Take $U(t) = M(t)$ for $t \le 13$, $U(14) = 24$, $U(15) = 26$, $U(16) = 28$, $U(17) = 29$ from~\cite[Theorem~1.2(2)--(3)]{Tom26f}, the bounds of Theorem~\ref{thm:log-and-pow2}, and $U(t) \le t + U(\lfloor t/2 \rfloor)$ from~\cite[Lemma~3.1(2)]{Tom26c}, updating $U$ as each new bound is proved, in increasing order of $r$. Every pair $(r, r + N)$ to be excluded appears in Table~\ref{tab:prop-cases}; in each row every tuple allowed by Lemma~\ref{lem:exclusion} satisfies $q^* > j$ and $r - p^* > q^*$, and the listed entries satisfy the exclusion condition. At $r = 40$ two values are excluded in turn ($r + N = 75$, then $74$), starting from the bound $M(40) \le 2 \cdot 40 - \lfloor \log_2 40 \rfloor = 75$ of Theorem~\ref{thm:log-and-pow2}(1); the doubling bound $40 + U(20) = 76$ is weaker. The consequences follow from $M(r) \le r + M(\lfloor r/2 \rfloor)$: $M(50) \le 50 + 44$, $M(51) \le 51 + 44$, $M(62) \le 62 + 56$, and inductively $M(2^m - 1) \le 2^m - 1 + M(2^{m - 1} - 1) \le 2^{m + 1} - m - 3$ starting from $M(31) \le 56$.
\end{proof}

{\small
\begin{longtable}{@{}rrccl@{}}
\caption{Cases of Lemma~\ref{lem:exclusion} used in the proof of Proposition~\ref{prop:small-drops}.}\label{tab:prop-cases}\\
\toprule
$r$ & $r + N$ & $(r_Q, r_R, \Delta_Q)$ & $(c, p^*, j, q^*, \Delta')$ & admissible $r_{Q_Q}$: $S$ ($w$) \\
\midrule
\endfirsthead
\toprule
$r$ & $r + N$ & $(r_Q, r_R, \Delta_Q)$ & $(c, p^*, j, q^*, \Delta')$ & admissible $r_{Q_Q}$: $S$ ($w$) \\
\midrule
\endhead
25 & 45 & $(12,12,1)$ & $(0,0,12,20,1)$ & $6$: $S=2$, $w=3$ \\
25 & 45 & $(12,13,0)$ & $(0,0,12,20,0)$ & $6$: $S=0$ \\
31 & 57 & $(15,15,1)$ & $(0,0,15,26,1)$ & $7$: $S=3$, $w=10$ \\
31 & 57 & $(15,16,0)$ & $(0,0,15,26,0)$ & $7$: $S=1$, $w=0$ \\
33 & 61 & $(16,16,1)$ & $(0,0,16,28,1)$ & $8$: $S=0$ \\
33 & 61 & $(16,17,0)$ & $(0,0,16,28,0)$ & $8$: $S=-2$ \\
34 & 63 & $(17,17,0)$ & $(0,0,17,29,0)$ & $8$: $S=0$; $9$: $S=-4$ \\
35 & 64 & $(17,17,1)$ & $(0,0,17,29,1)$ & $8$: $S=2$, $w=3$; $9$: $S=-2$ \\
35 & 64 & $(17,17,1)$ & $(1,1,16,28,0)$ & $8$: $S=-2$ \\
35 & 64 & $(17,17,1)$ & $(2,3,15,26,0)$ & $7$: $S=1$, $w=0$ \\
35 & 64 & $(17,18,0)$ & $(0,0,17,29,0)$ & $8$: $S=0$; $9$: $S=-4$ \\
36 & 67 & $(18,18,0)$ & $(0,0,18,31,0)$ & $8$: $S=3$, $w=10$; $9$: $S=-3$ \\
38 & 71 & $(19,19,0)$ & $(0,0,19,33,0)$ & $9$: $S=0$ \\
39 & 72 & $(19,19,1)$ & $(0,0,19,33,1)$ & $9$: $S=2$, $w=3$ \\
39 & 72 & $(19,20,0)$ & $(0,0,19,33,0)$ & $9$: $S=0$ \\
40 & 75 & $(20,20,0)$ & $(0,0,20,35,0)$ & $10$: $S=-3$ \\
40 & 75 & $(20,20,0)$ & $(0,0,20,36,0)$ & none \\
40 & 74 & $(20,20,0)$ & $(0,0,20,34,0)$ & $9$: $S=2$, $w=3$; $10$: $S=-2$ \\
40 & 74 & $(20,20,0)$ & $(0,0,20,35,0)$ & $10$: $S=-3$ \\
40 & 74 & $(20,20,0)$ & $(0,0,20,36,0)$ & none \\
\bottomrule
\end{longtable}
}

\begin{proof}[Proof of Theorem~\ref{thm:log-plus-one}]
Put $T(r) := 2r - \lfloor \log_2 r \rfloor - 1$, and build $U$ in increasing order of $r$ from the bounds used for Proposition~\ref{prop:small-drops}, the proposition itself, and $U(r) \le r + U(\lfloor r/2 \rfloor)$. For $14 \le r \le 255$ this gives $U(r) \le T(r)$ except at $r = 16, 20, 28$, where $U(r) = T(r) + 1$; whenever the inherited bound exceeds $T(r)$ with $r \ge 29$, the excluded values are listed in Table~\ref{tab:thm-cases}, which satisfies the exclusion condition row by row. Table~\ref{tab:thm-cases} excludes exactly one value at each listed rank. The odd ranks $41$ and $57$ appear because their inherited bounds $41 + U(20)$ and $57 + U(28)$ exceed $T(41)$ and $T(57)$. At $r = 56$ the starting bound is $2 \cdot 56 - \lfloor \log_2 56 \rfloor = 107$ from Theorem~\ref{thm:log-and-pow2}(1).

Let $r \ge 256$ and assume $U(t) \le T(t)$ for $29 \le t < r$, with $g(t) := 2t - U(t) \ge 1$ for all $t \ge 1$. If $r = 2k + 1$, then $k \ge 128$ and $M(r) \le r + M(k) \le 2k + 1 + T(k) = T(r)$. If $r = 2k$, let $m := \lfloor \log_2 k \rfloor \ge 7$, so $T(2k) = 2k + T(k) - 1$ and $T(k) > T(k - 1) \ge M(k - 1)$. Suppose $\ncrk(L) > T(2k)$ with $\crk(L) = 2k$, so $N \ge T(k)$. Since $U(t) \le 52 < T(k)$ for $t \le 28$ and $U(t) \le T(t) < T(k) \le N$ for $29 \le t < k$, we have $m_0 = k$; hence $r_Q = r_R = k$, $\Delta_Q = 0$ and $q = T(k)$, and $(0, q)$ is the unique minimal compression of $Q$. With $j = k$ and $q^* - j = k - m - 1$, any admissible $r_{Q_Q}$ has $r_{Q_Q}, k - r_{Q_Q} > (k - m - 1)/2 \ge 2^{m - 2}$ (as $U(t) \le 2t - 1$), hence both exceed $28$; thus $g(r_{Q_Q}), g(k - r_{Q_Q}) \ge m - 1$, and the larger of the two ranks is at least $2^{m - 1}$, so its value of $g$ is at least $m$. Hence $U(k - r_{Q_Q}) \le k + m + 1 - g(r_{Q_Q}) - g(k - r_{Q_Q}) \le k - m + 2 < k$, and line~4 of the chain in Step~3 of Section~\ref{sec:poly}, together with~\eqref{eq:rQQ-lb}, gives
\[
  0 < k + p_c + M(\mathrm{arg}) - q \le 4(m + 1) - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) \le 7 - m \le 0,
\]
a contradiction. By induction $U(r) \le T(r)$ for all $r \ge 29$. The slice-rank bound follows from~\cite[Theorem~1.2(4) and Lemma~2.1]{Tom26c}.
\end{proof}

{\small
\begin{longtable}{@{}rrccl@{}}
\caption{Cases of Lemma~\ref{lem:exclusion} used in the base range $29 \le r \le 255$ of Theorem~\ref{thm:log-plus-one}.}\label{tab:thm-cases}\\
\toprule
$r$ & $r + N$ & $(r_Q, r_R, \Delta_Q)$ & $(c, p^*, j, q^*, \Delta')$ & admissible $r_{Q_Q}$: $S$ ($w$) \\
\midrule
\endfirsthead
\toprule
$r$ & $r + N$ & $(r_Q, r_R, \Delta_Q)$ & $(c, p^*, j, q^*, \Delta')$ & admissible $r_{Q_Q}$: $S$ ($w$) \\
\midrule
\endhead
41 & 77 & $(20,20,1)$ & $(0,0,20,36,1)$ & none \\
41 & 77 & $(20,21,0)$ & $(0,0,20,36,0)$ & none \\
42 & 79 & $(21,21,0)$ & $(0,0,21,37,0)$ & $10$: $S=-2$ \\
44 & 83 & $(22,22,0)$ & $(0,0,22,39,0)$ & none \\
48 & 91 & $(24,24,0)$ & $(0,0,24,43,0)$ & $12$: $S=-3$ \\
56 & 107 & $(28,28,0)$ & $(0,0,28,51,0)$ & $14$: $S=-3$ \\
56 & 107 & $(28,28,0)$ & $(0,0,28,52,0)$ & none \\
57 & 109 & $(28,28,1)$ & $(0,0,28,52,1)$ & none \\
57 & 109 & $(28,29,0)$ & $(0,0,28,52,0)$ & none \\
58 & 111 & $(29,29,0)$ & $(0,0,29,53,0)$ & $14$: $S=0$ \\
60 & 115 & $(30,30,0)$ & $(0,0,30,55,0)$ & $15$: $S=-3$ \\
66 & 126 & $(33,33,0)$ & $(0,0,33,60,0)$ & $16$: $S=-1$; $17$: $S=-5$ \\
68 & 130 & $(34,34,0)$ & $(0,0,34,62,0)$ & $16$: $S=2$, $w=3$; $17$: $S=-4$ \\
72 & 138 & $(36,36,0)$ & $(0,0,36,66,0)$ & $18$: $S=-4$ \\
74 & 142 & $(37,37,0)$ & $(0,0,37,68,0)$ & $18$: $S=-1$ \\
76 & 146 & $(38,38,0)$ & $(0,0,38,70,0)$ & $19$: $S=-4$ \\
82 & 158 & $(41,41,0)$ & $(0,0,41,76,0)$ & $20$: $S=-1$; $21$: $S=-5$ \\
84 & 162 & $(42,42,0)$ & $(0,0,42,78,0)$ & $20$: $S=2$, $w=3$; $21$: $S=-4$ \\
86 & 166 & $(43,43,0)$ & $(0,0,43,80,0)$ & $21$: $S=-1$ \\
88 & 170 & $(44,44,0)$ & $(0,0,44,82,0)$ & $22$: $S=-4$ \\
90 & 174 & $(45,45,0)$ & $(0,0,45,84,0)$ & $22$: $S=-3$ \\
92 & 178 & $(46,46,0)$ & $(0,0,46,86,0)$ & none \\
96 & 186 & $(48,48,0)$ & $(0,0,48,90,0)$ & $24$: $S=-4$ \\
98 & 190 & $(49,49,0)$ & $(0,0,49,92,0)$ & $24$: $S=-3$ \\
100 & 194 & $(50,50,0)$ & $(0,0,50,94,0)$ & none \\
104 & 202 & $(52,52,0)$ & $(0,0,52,98,0)$ & none \\
108 & 210 & $(54,54,0)$ & $(0,0,54,102,0)$ & none \\
112 & 218 & $(56,56,0)$ & $(0,0,56,106,0)$ & $28$: $S=-2$ \\
114 & 222 & $(57,57,0)$ & $(0,0,57,108,0)$ & $28$: $S=-1$; $29$: $S=-5$ \\
116 & 226 & $(58,58,0)$ & $(0,0,58,110,0)$ & $28$: $S=2$, $w=3$; $29$: $S=-4$ \\
118 & 230 & $(59,59,0)$ & $(0,0,59,112,0)$ & $29$: $S=-1$ \\
120 & 234 & $(60,60,0)$ & $(0,0,60,114,0)$ & $30$: $S=-4$ \\
122 & 238 & $(61,61,0)$ & $(0,0,61,116,0)$ & $30$: $S=-3$ \\
124 & 242 & $(62,62,0)$ & $(0,0,62,118,0)$ & none \\
130 & 253 & $(65,65,0)$ & $(0,0,65,123,0)$ & $32$: $S=-2$ \\
132 & 257 & $(66,66,0)$ & $(0,0,66,125,0)$ & $33$: $S=-5$ \\
134 & 261 & $(67,67,0)$ & $(0,0,67,127,0)$ & $33$: $S=-2$ \\
136 & 265 & $(68,68,0)$ & $(0,0,68,129,0)$ & $34$: $S=-5$ \\
138 & 269 & $(69,69,0)$ & $(0,0,69,131,0)$ & $34$: $S=-4$ \\
140 & 273 & $(70,70,0)$ & $(0,0,70,133,0)$ & none \\
144 & 281 & $(72,72,0)$ & $(0,0,72,137,0)$ & $36$: $S=-5$ \\
146 & 285 & $(73,73,0)$ & $(0,0,73,139,0)$ & $36$: $S=-2$ \\
148 & 289 & $(74,74,0)$ & $(0,0,74,141,0)$ & $37$: $S=-5$ \\
150 & 293 & $(75,75,0)$ & $(0,0,75,143,0)$ & $37$: $S=-2$ \\
152 & 297 & $(76,76,0)$ & $(0,0,76,145,0)$ & $38$: $S=-5$ \\
154 & 301 & $(77,77,0)$ & $(0,0,77,147,0)$ & $38$: $S=-4$ \\
156 & 305 & $(78,78,0)$ & $(0,0,78,149,0)$ & none \\
160 & 313 & $(80,80,0)$ & $(0,0,80,153,0)$ & none \\
164 & 321 & $(82,82,0)$ & $(0,0,82,157,0)$ & $41$: $S=-5$ \\
166 & 325 & $(83,83,0)$ & $(0,0,83,159,0)$ & $41$: $S=-2$ \\
168 & 329 & $(84,84,0)$ & $(0,0,84,161,0)$ & $42$: $S=-5$ \\
170 & 333 & $(85,85,0)$ & $(0,0,85,163,0)$ & $42$: $S=-2$ \\
172 & 337 & $(86,86,0)$ & $(0,0,86,165,0)$ & $43$: $S=-5$ \\
174 & 341 & $(87,87,0)$ & $(0,0,87,167,0)$ & $43$: $S=-2$ \\
176 & 345 & $(88,88,0)$ & $(0,0,88,169,0)$ & $44$: $S=-5$ \\
178 & 349 & $(89,89,0)$ & $(0,0,89,171,0)$ & $44$: $S=-2$ \\
180 & 353 & $(90,90,0)$ & $(0,0,90,173,0)$ & $45$: $S=-5$ \\
182 & 357 & $(91,91,0)$ & $(0,0,91,175,0)$ & $45$: $S=-2$ \\
184 & 361 & $(92,92,0)$ & $(0,0,92,177,0)$ & $46$: $S=-5$ \\
186 & 365 & $(93,93,0)$ & $(0,0,93,179,0)$ & $46$: $S=-4$ \\
188 & 369 & $(94,94,0)$ & $(0,0,94,181,0)$ & none \\
192 & 377 & $(96,96,0)$ & $(0,0,96,185,0)$ & $48$: $S=-5$ \\
194 & 381 & $(97,97,0)$ & $(0,0,97,187,0)$ & $48$: $S=-2$ \\
196 & 385 & $(98,98,0)$ & $(0,0,98,189,0)$ & $49$: $S=-5$ \\
198 & 389 & $(99,99,0)$ & $(0,0,99,191,0)$ & $49$: $S=-2$ \\
200 & 393 & $(100,100,0)$ & $(0,0,100,193,0)$ & $50$: $S=-5$ \\
202 & 397 & $(101,101,0)$ & $(0,0,101,195,0)$ & $50$: $S=-4$ \\
204 & 401 & $(102,102,0)$ & $(0,0,102,197,0)$ & none \\
208 & 409 & $(104,104,0)$ & $(0,0,104,201,0)$ & $52$: $S=-5$ \\
210 & 413 & $(105,105,0)$ & $(0,0,105,203,0)$ & $52$: $S=-4$ \\
212 & 417 & $(106,106,0)$ & $(0,0,106,205,0)$ & none \\
216 & 425 & $(108,108,0)$ & $(0,0,108,209,0)$ & $54$: $S=-5$ \\
218 & 429 & $(109,109,0)$ & $(0,0,109,211,0)$ & $54$: $S=-4$ \\
220 & 433 & $(110,110,0)$ & $(0,0,110,213,0)$ & none \\
224 & 441 & $(112,112,0)$ & $(0,0,112,217,0)$ & $56$: $S=-5$ \\
226 & 445 & $(113,113,0)$ & $(0,0,113,219,0)$ & $56$: $S=-2$ \\
228 & 449 & $(114,114,0)$ & $(0,0,114,221,0)$ & $57$: $S=-5$ \\
230 & 453 & $(115,115,0)$ & $(0,0,115,223,0)$ & $57$: $S=-2$ \\
232 & 457 & $(116,116,0)$ & $(0,0,116,225,0)$ & $58$: $S=-5$ \\
234 & 461 & $(117,117,0)$ & $(0,0,117,227,0)$ & $58$: $S=-2$ \\
236 & 465 & $(118,118,0)$ & $(0,0,118,229,0)$ & $59$: $S=-5$ \\
238 & 469 & $(119,119,0)$ & $(0,0,119,231,0)$ & $59$: $S=-2$ \\
240 & 473 & $(120,120,0)$ & $(0,0,120,233,0)$ & $60$: $S=-5$ \\
242 & 477 & $(121,121,0)$ & $(0,0,121,235,0)$ & $60$: $S=-2$ \\
244 & 481 & $(122,122,0)$ & $(0,0,122,237,0)$ & $61$: $S=-5$ \\
246 & 485 & $(123,123,0)$ & $(0,0,123,239,0)$ & $61$: $S=-2$ \\
248 & 489 & $(124,124,0)$ & $(0,0,124,241,0)$ & $62$: $S=-5$ \\
250 & 493 & $(125,125,0)$ & $(0,0,125,243,0)$ & $62$: $S=-4$ \\
252 & 497 & $(126,126,0)$ & $(0,0,126,245,0)$ & none \\
\bottomrule
\end{longtable}
}

\subsection*{Open questions}
We close with three open problems.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item What is the true asymptotic growth rate of $\Delta(r) = 2r - M(r)$ between our lower bound $\Omega(r^{\log_2(6/5) - \varepsilon})$ ($\approx r^{0.263}$) and the Catalan upper bound $O(r / \log r)$ from the exterior spaces $X(p, 2p + 1)$~\cite{DM18}? In particular, can coupled two-stage Schur-complement bounds on $Q$ and $R$ raise the exponent beyond $\frac{1}{3}$ or $\frac{1}{2}$?
  \item For degree-$d$ multilinear partition rank ($d \ge 2$), Theorem~\ref{thm:poly-defect}(3) saves a term $\Omega(d\, r^{1/4})$ below $2^d r$. Can a direct multilinear version of Proposition~\ref{prop:master-schur} give a saving growing exponentially in $d$, such as $2^d r - \Omega_d(r^\alpha)$ with constant proportional to $2^d$?
  \item For bounded-dimension matrix spaces $L$ with $\dim_F(L) \le 4$, the upper bound $\alpha_F(4) \le \frac{259}{162}$~\cite{Tom26e} and exact table $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for $0 \le r \le 12$~\cite{Tom26f} leave $r = 13$ and $r = 14$ as the first open ranks; does $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ hold for every $r \ge 0$?
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}